\documentclass[aps,prapplied,twocolumn,superscriptaddress,longbibliography,floatfix]{revtex4-2}

\usepackage{amsmath,amssymb,amsfonts}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{dcolumn}
\usepackage{bm}
\usepackage{hyperref}
\usepackage{xcolor}

\hypersetup{
  colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue
}

\newcommand{\ket}[1]{\lvert #1 \rangle}
\newcommand{\bra}[1]{\langle #1 \rvert}
\newcommand{\Tr}{\mathrm{Tr}}
\newcommand{\TVD}{\mathrm{TVD}}
\newcommand{\VIF}{\mathrm{VIF}}
\newcommand{\MSE}{\mathrm{MSE}}

\begin{document}

\title{Reset-amortized IQP sampling and DQC1 trace estimation on a superconducting processor with gate-level access}

\author{Robert Kadlec}
\email{kadlecr@mail.muni.cz}
\thanks{ORCID: \href{https://orcid.org/0009-0003-9245-8130}{0009-0003-9245-8130}}
\affiliation{Masaryk University, Brno, Czech Republic}

\date{December 15, 2026}

\begin{abstract}
Passive initialization can dominate hardware execution time for short superconducting circuits, while cloud wall-clock time also includes service and queueing overhead. Restless execution has been established for qubit tune-up, randomized benchmarking, and process tomography---where the previous outcome serves as a labelled input state---yet its application to computational sampling and trace-estimation workloads remains largely unexplored. Here we demonstrate that for two diagonal non-Clifford circuit families---instantaneous quantum polynomial-time (IQP) sampling and one-clean-qubit ($\mathrm{DQC1}$) trace estimation of diagonal unitaries---the previous projective readout defines an exact classical reference frame, allowing multi-step within-shot execution without intermediate resets or active feedback. On QuTech \texttt{Tuna-9}, a single-job repeat-measurement screen (Block~A0) rejects a triple exhibiting a strong excitation-transfer signature ($\{q_4,q_2,q_5\}$, $4.08\%$ two-qubit swap, $3.74\;\mathrm{pp}$ non-factorizable residual) and selects a low-crosstalk chain ($\{q_4,q_6,q_8\}$, $0.42\;\mathrm{pp}$ residual). On five-step non-Clifford Echo-IQP ($\theta = 55^\circ$), reset-free within-shot chaining achieves a $4.54\times$ higher physical quantum processing unit (QPU) sampling rate ($4.53\times$ wall-clock, $\VIF_{L_2} = 0.9985$) and, within a stationary calibration-inclusive risk model, a $3.15\times$ lower mitigated production variance coefficient per QPU-second with no increase in estimated asymptotic error floor; mitigated restless and reset distributions differ by $1.19$--$1.53\%$ $\TVD$ ($1\%$ equivalence was not established), and substituting a $27\;\mathrm{h}$-older Block~A0 calibration changed the corrected distribution for the same production data by $2.2\times 10^{-4}\;\TVD$. Extending frame tracking to Echo-DQC1 ($\phi = 60^\circ$) with a gate-matched four-$\mathrm{CZ}$ identity reference and a post-wait register-$X$ flip probes the combined influence of register polarization and conditional phase errors ($+6.31^\circ$ shift), yielding an exploratory symmetrized trace of $0.777\,e^{i\,57.1^\circ}$ ($6.3\%$ from nominal $0.75\,e^{i\,60^\circ}$).
\end{abstract}

\maketitle

\section{Introduction}
\label{sec:intro}

Superconducting transmon processors execute single- and two-qubit gates on tens-of-nanoseconds timescales, whereas thermal reinitialization requires waiting several multiples of the energy-relaxation time $T_1$---typically $100$--$500\;\mu\mathrm{s}$---between shots. Consequently, passive reset can dominate hardware execution time for short circuits. Active unconditional microwave reset~\cite{Geerlings2013Reset,Magnard2018Reset} and measurement-based feedback reduce initialization latency, but require dedicated resonator modes, extra calibration, or low-latency conditional control that is frequently unavailable on cloud-accessible gate-level quantum processors.

An alternative paradigm, \emph{restless} (or reset-amortized) execution, omits intermediate initialization and treats each projective measurement outcome as the starting state for the subsequent circuit~\cite{Rol2017Restless,Werninghaus2021Restless,Tornow2022Restless}. Previous superconducting demonstrations established dramatic speedups for single-qubit tune-up, Rabi oscillations, randomized benchmarking, and two-qubit $\mathrm{SU}(4)$ process tomography~\cite{Rol2017Restless,Werninghaus2021Restless,Tornow2022Restless}, where Pauli frame updates, state-averaged fidelities, or labelled tomographic inputs absorb arbitrary computational starting states. Extending restless execution to computational non-Clifford \emph{sampling} and \emph{trace-estimation} workloads poses three distinct challenges: (i) identifying non-Clifford circuit families whose target output distributions remain classically trackable from arbitrary computational basis inputs; (ii) diagnosing and avoiding correlated multi-qubit repeat-measurement transitions (such as state swaps) that violate factorizable mitigation assumptions; and (iii) quantifying finite-sample autocorrelation, calibration-overhead amortization, and register-relaxation sensitivity under realistic hardware constraints.

In this work, we formulate and experimentally validate gate-level reset-amortized execution for two foundational non-Clifford primitives on a physical nine-qubit superconducting processor (QuTech \texttt{Tuna-9}, accessed via Quantum Inspire~\cite{Last2020QI} using \texttt{cQASM 3.0}~\cite{QuTech2024cQASM3}, originating from the \texttt{cQASM} language family~\cite{Khammassi2018cQASM}):
\begin{enumerate}
  \item \emph{Non-Clifford instantaneous quantum polynomial-time (IQP) sampling}~\cite{Shepherd2009IQP,Bremner2016IQP}, where any circuit of the form $U = H^{\otimes n} D H^{\otimes n}$ with arbitrary diagonal non-Clifford phase operator $D$ satisfies exact bitwise XOR equivariance under computational starting states, $P(x_t \mid x_{t-1}) = P_0(x_t \oplus x_{t-1})$.
  \item \emph{Deterministic quantum computation with one clean qubit ($\mathrm{DQC1}$) for diagonal unitaries}~\cite{Knill1998DQC1,Wang2019DQC1}, where frame-tracking the control ancilla parity $s_t = (-1)^{c_t \oplus c_{t-1}}$ eliminates ancilla reset while terminal Hadamard-like rotations on the target register reuse post-measurement outcomes to synthesize an approximately maximally mixed diagonal register at zero within-shot reset cost.
\end{enumerate}

Preliminary results from this research program were reported in Ref.~\cite{Kadlec2026PassiveCeiling} (DOI:\,\href{https://doi.org/10.5281/zenodo.25218366}{10.5281/zenodo.25218366}; see also the standalone diagnostic suite in Ref.~\cite{Kadlec2026Tuna9Xray}). The present article reports subsequent Echo-IQP and Echo-DQC1 experiments on $\{q_4,q_6,q_8\}$ and revised analyses, superseding the preliminary un-echoed $\{q_1,q_4,q_6\}$ IQP runs and alternating-$X$ correlation heuristics of Ref.~\cite{Kadlec2026PassiveCeiling}; data reused from earlier waves are explicitly identified by job and archive in the Supplemental Material~\cite{SupplementalMaterial}. All primary estimators use $0\%$ post-selection on $100\%$ lossless raw histograms, while input-conditioned and step-restricted analyses are explicitly labelled as diagnostics.

\section{Classical Frame-Tracking Theory}
\label{sec:theory}

\subsection{Exact XOR equivariance for non-Clifford IQP sampling}
\label{sec:theory_iqp}

Consider an $n$-qubit IQP unitary
\begin{equation}
  U_{\mathrm{IQP}} = H^{\otimes n} D H^{\otimes n}, \qquad
  D = \sum_{z \in \{0,1\}^n} e^{i\phi(z)} \ket{z}\bra{z},
  \label{eq:iqp}
\end{equation}
where $\phi(z) \in \mathbb{R}$ is an arbitrary (in general non-Clifford) real phase function. Suppose that at step $t-1$ a projective computational-basis measurement leaves the register in state $\ket{x_{t-1}} = X^{x_{t-1}} \ket{0^n}$, where $X^{x} = \bigotimes_{j=1}^n X_j^{x_j}$. Using $H^{\otimes n} X^{x} = Z^{x} H^{\otimes n}$ and the fact that every Pauli-$Z$ string commutes with any diagonal operator $D$, we obtain
\begin{align}
  U_{\mathrm{IQP}} \ket{x_{t-1}}
  &= H^{\otimes n} D Z^{x_{t-1}} H^{\otimes n} \ket{0^n} \nonumber \\
  &= H^{\otimes n} Z^{x_{t-1}} D H^{\otimes n} \ket{0^n}
   = X^{x_{t-1}} U_{\mathrm{IQP}} \ket{0^n}.
  \label{eq:iqp_equiv}
\end{align}
Consequently, the ideal transition probability from $\ket{x_{t-1}}$ to $\ket{x_t}$ satisfies
\begin{equation}
  P_{\mathrm{ideal}}(x_t \mid x_{t-1}) = P_0(x_t \oplus x_{t-1}),
  \label{eq:xor_frame}
\end{equation}
where $P_0(d) = \lvert \bra{d} U_{\mathrm{IQP}} \ket{0^n} \rvert^2$ is the target distribution from $\ket{0^n}$. Crucially, Eq.~\eqref{eq:xor_frame} holds for \emph{arbitrary} non-Clifford diagonal phases $\phi(z)$ (including continuous single- and multi-qubit $Z$ rotations), requiring neither classical post-selection nor hardware reset: recording $K+1$ consecutive measurements $(x_0, x_1, \dots, x_K)$ within a single shot produces $K$ valid frame-tracked samples $d_t = x_t \oplus x_{t-1}$ ($t = 1, \dots, K$).

On physical hardware, readout assignment errors and finite $T_1$ decay during the inter-measurement ringdown window perturb both $x_{t-1}$ and $x_t$. Let $A$ denote the $2^n \times 2^n$ classical transition matrix characterizing consecutive repeat measurements separated by the ringdown delay (measured directly by Block~A0 below). For an approximately uniform pre-step state distribution $x_{t-1}$ and independent differential steps $d_t$, bitwise XOR tracking symmetrizes directional asymmetry ($p_{01} \neq p_{10}$): averaging over prior bit labels maps a single-qubit binary channel $(p_{01}, p_{10})$ onto a symmetric bit-flip channel~\cite{Werninghaus2021Restless,Bravyi2021RO,vandenBerg2022RO}
\begin{equation}
  M_{\mathrm{diff}}^{(1)} = \frac{1}{2}\!\left(A^{(1)} + X A^{(1)} X\right)
  = \begin{pmatrix} 1 - \epsilon_{\mathrm{diff}} & \epsilon_{\mathrm{diff}} \\ \epsilon_{\mathrm{diff}} & 1 - \epsilon_{\mathrm{diff}} \end{pmatrix},
  \label{eq:mdiff}
\end{equation}
with $\epsilon_{\mathrm{diff}} = \frac{1}{2}(p_{01} + p_{10})$, defining $M_{\mathrm{A0}} = \bigotimes_{j=1}^n M_{\mathrm{diff}}^{(j)}$. We use this twirling identity to define an independently calibrated, factorized correction model (with no parameters fitted to the ideal target); its transfer from repeat-measurement data to computational steps is an empirical modeling assumption assessed through the held-out production comparisons below.

Because consecutive differential outputs $d_t = x_t \oplus x_{t-1}$ and $d_{t+1} = x_{t+1} \oplus x_t$ share the noisy readout $x_t$, they exhibit lag-1 covariance even when the underlying quantum steps are independent. Rather than relying on single-bit autoregressive heuristics~\cite{SupplementalMaterial}, we compute the exact empirical block-sum variance inflation factor directly on the $K$-step histogram estimator $\hat{p} = \frac{1}{NK}\sum_{i=1}^N \sum_{t=1}^K \mathbf{e}_{d_{i,t}}$,
\begin{equation}
  \VIF_{L_2} = \frac{\sum_{d=0}^{2^n-1} \mathrm{Var}\!\left(\sum_{t=1}^K \mathbf{1}[d_t = d]\right)}{\sum_{d=0}^{2^n-1} \sum_{t=1}^K p_t(d)\,[1 - p_t(d)]}.
  \label{eq:vif}
\end{equation}
Equation~\eqref{eq:vif} compares the observed block-sum variance with an independent-step reference having the same stepwise marginal distributions. For independent physical-shot blocks and stationary step marginals $p_t = p$, the effective sample count is $N_{\mathrm{eff}} = NK / \VIF_{L_2}$; for nonstationary step marginals, we report Eq.~\eqref{eq:vif} as a block-variance statistic rather than an exact i.i.d.-equivalent sample count.

\subsection{Reset-amortized frame tracking for diagonal $\mathrm{DQC1}$ trace estimation}
\label{sec:theory_dqc1}

In the $\mathrm{DQC1}$ model~\cite{Knill1998DQC1}, a single pure control qubit $c$ coupled to an $m$-qubit maximally mixed register $\rho_r = I / 2^m$ estimates the normalized unitary trace $\tau = \Tr(U)/2^m$ via $\langle X_c \rangle + i \langle Y_c \rangle = \tau$. Previous superconducting $\mathrm{DQC1}$ demonstrations synthesized mixed registers via adaptive Kraus channels and discussed iterative operations without resetting the register~\cite{Wang2019DQC1}; removing reset on \emph{both} the register and the control ancilla additionally requires classical frame tracking of the ancilla outcome $c_{t-1} \in \{0,1\}$.

We restrict our frame-tracking derivation here to \emph{diagonal} target unitaries $U = \mathrm{diag}(e^{i\phi_r})$ acting on an $m=2$ register $(q_A, q_B)$ controlled by $q_C$. At step $t$, starting from computational state $\ket{r_{t-1}, c_{t-1}}$, applying $Y_{90}$ to $q_C$ prepares $\frac{1}{\sqrt{2}}(\ket{0} + (-1)^{c_{t-1}}\ket{1})$ up to an irrelevant global phase. Applying $\mathrm{c}\text{-}U = \sum_r \ket{r}\bra{r} \otimes \mathrm{diag}(1, e^{i\phi_r})$ followed by the quadrature rotation $-Y_{90}$ ($\mathrm{Re}$) or $+X_{90}$ ($\mathrm{Im}$) on $q_C$ yields
\begin{equation}
  \langle Z_C \rangle_t = (-1)^{c_{t-1}} \times
  \begin{cases}
    \cos\phi_{r_{t-1}}, & \text{Re quadrature}, \\
    \sin\phi_{r_{t-1}}, & \text{Im quadrature}.
  \end{cases}
  \label{eq:dqc1_frame}
\end{equation}
Multiplying the measured Pauli outcome $(-1)^{c_t}$ by $(-1)^{c_{t-1}}$, i.e., evaluating the differential parity $s_t = (-1)^{c_t \oplus c_{t-1}}$, cancels the unreset ancilla state $c_{t-1}$ identically. Simultaneously, applying $Y_{90}$ to each register qubit $(q_A, q_B)$ immediately before computational readout scrambles the post-step computational-basis probabilities toward uniformity ($\pi(r) \approx 1/4$) for step $t+1$ without active reset or ancillary randomization qubits (terminal $Y_{90}$ suffices for diagonal $U$, without implying automatic register preparation for general non-diagonal $\mathrm{DQC1}$ circuits). For the target unitary used here, Step~1 (which starts from the hardware reset state $\ket{000}$) probes $\langle 00 | U | 00 \rangle = 1$ rather than the normalized trace $\tau$, providing a built-in diagnostic contrast against the dirty trace-estimation steps $t = 2, \dots, K+1$.

\section{Hardware Architecture, Echo Compilation, and Block A0 Screening}
\label{sec:hardware}

\subsection{Processor parameters and native echo compilation}

All experiments were executed sequentially on the physical 9-qubit transmon processor QuTech \texttt{Tuna-9} (\texttt{backend\_type\_id = 6}, TU Delft, $16\,384$ shots per job, zero emulator submissions, $100\%$ lossless raw bitstring archives verified by SHA-256 checksums). Hardware initialization is retained between physical shots; reset is omitted between computational steps within each shot. Session-start diagnostic characterization (\texttt{TUNA9-XRAY}~\cite{Kadlec2026Tuna9Xray}) measured $T_1 = (13.7, 18.5, 14.8)\;\mu\mathrm{s}$ and single-shot readout fidelities $(98.8\%, 97.4\%, 97.7\%)$ on the selected chain $(q_4, q_6, q_8)$, with native $20\;\mathrm{ns}$ single-qubit gates, $60\;\mathrm{ns}$ $\mathrm{CZ}$ gates, $800\;\mathrm{ns}$ dispersive readout, and a $\approx 503\;\mu\mathrm{s}$ physical shot repetition cycle ($8.24\;\mathrm{s}$ per $16\,384$-shot baseline job). In the accessed backend configuration, we used an 18-bit measurement record (\texttt{bit[18]}, bounding three-qubit chains to $K+1 = 6$ measurements or $K = 5$ chained samples per shot), native single-qubit primitives $\{X, X_{90}, -X_{90}, Y_{90}, -Y_{90}, R_y(\theta)\}$ quantized to $5^\circ$ increments, and an inserted $600\;\mathrm{ns}$ inter-measurement wait (\texttt{wait(30)} across barriered qubits) to allow resonator ringdown.

For three-qubit IQP on a linear chain $[q_A, q_C, q_B]$, we avoid virtual $R_z$ sign-convention ambiguity~\cite{Kadlec2026Tuna9Xray} by synthesizing $Z$-rotations natively as $R_z(\alpha) = X_{90} R_y(\alpha) (-X_{90})$ and separately inserting a central dynamical-decoupling $X^{\otimes 3}$ echo~\cite{Viola1999DD} between $\mathrm{CZ}(q_A, q_C)$ and $\mathrm{CZ}(q_C, q_B)$ with $5^\circ$-quantized half-rotations ($\theta_1 = 30^\circ, \theta_2 = 25^\circ$ at $\theta = 55^\circ$; total circuit duration $340\;\mathrm{ns}$; full chronological gate listings in Supplemental Material~\cite{SupplementalMaterial}). The echo is designed to refocus quasistatic detuning; the echoed $\theta = 55^\circ$ implementation on $\{q_4, q_6, q_8\}$ yielded a raw $\TVD$ of $0.0967$. The earlier un-echoed value of $0.203$ in Ref.~\cite{Kadlec2026PassiveCeiling} was obtained on a different qubit triple ($\{q_1, q_4, q_6\}$) and in a different hardware epoch, so this comparison does not isolate the effect of the echo.

\subsection{Block A0 screening rejects excitation-transfer triples}

Our tensor-product mitigation model $M_{\mathrm{A0}}$ assumes approximately independent inter-step errors across qubits; restless execution itself does not require this factorization, but correlated repeat-measurement transitions degrade factorized label mitigation. Before executing computational workloads, we perform a single-job repeat-measurement screen (\emph{Block~A0}): prepare $Y_{90}^{\otimes 3}\ket{000} = \ket{+++}$, then apply six simultaneous computational-basis measurements separated by $600\;\mathrm{ns}$ waits (\texttt{bit[18]}, $5 \times 16\,384 = 81\,920$ transitions per job). We compare the empirical $8 \times 8$ transition matrix $P_{\mathrm{obs}}(x_{t+1}\mid x_t)$ against the product of marginal single-qubit asymmetric transition matrices $P_{\mathrm{indep}} = \bigotimes_{j=1}^3 A^{(j)}$.

Figure~\ref{fig:fig1} demonstrates why Block~A0 screening is essential on this device. On the connected triple $\{q_4, q_2, q_5\}$, the repeat-measurement channel exhibits a strong excitation-transfer signature from $q_4$ into $q_2$: the non-factorizable residual reaches $\max \lvert P_{\mathrm{obs}} - P_{\mathrm{indep}}\rvert = 3.74\;\mathrm{pp}$, driven by a direct two-qubit swap $\ket{100}\to\ket{010}$ of $4.08\%$ ($q_4\to q_2$ conditional lift $+8.25\;\mathrm{pp}$) and a $2.04\%$ swap $q_5\to q_2$ [Fig.~\ref{fig:fig1}(b)]. Such correlated transitions inject state-dependent errors that poison factorized XOR label mitigation. By contrast, the adjacent chain $\{q_4, q_6, q_8\}$ exhibits a $9\times$ smaller maximum residual of $0.42\;\mathrm{pp}$ [Fig.~\ref{fig:fig1}(c)] and a $25\times$ smaller maximum two-qubit swap ($0.16\%$). We therefore lock $\{q_4, q_6, q_8\}$ for all subsequent IQP and $\mathrm{DQC1}$ experiments. A fresh Block~A0 re-characterization $27\;\mathrm{h}$ later after a $4\;\mathrm{h}$ hardware recalibration window (\texttt{w4e\_03}) confirmed low crosstalk ($\max\lvert P_{\mathrm{obs}} - P_{\mathrm{indep}}\rvert = 0.87\;\mathrm{pp}$) with per-qubit transition rates $(p_{01}, p_{10}) = (0.66\%, 11.04\%)$ on $q_4$, $(0.76\%, 13.86\%)$ on $q_6$, and $(1.26\%, 10.82\%)$ on $q_8$.

\begin{figure*}[t]
  \centering
  \includegraphics[width=\textwidth]{figures/fig1_architecture_blockA0.pdf}
  \caption{Hardware selection via single-job Block~A0 repeat-measurement screening on QuTech \texttt{Tuna-9}. (a) Planar 9-qubit connectivity showing the rejected triple $\{q_4, q_2, q_5\}$ (dashed red) and selected chain $\{q_4, q_6, q_8\}$ (solid blue), together with the classical frame-tracking relations for IQP and $\mathrm{DQC1}$. (b) Non-factorizable $8\times 8$ transition residual $P_{\mathrm{obs}}(x_{t+1}\mid x_t) - P_{\mathrm{indep}}$ on $\{q_4, q_2, q_5\}$ (6 rounds, $600\;\mathrm{ns}$ waits, $81\,920$ transitions), exposing a $3.74\;\mathrm{pp}$ residual driven by a $q_4\to q_2$ excitation-transfer signature ($4.08\%$). (c) Same screening on $\{q_4, q_6, q_8\}$, suppressing the maximum residual $9\times$ to $0.42\;\mathrm{pp}$ and two-qubit swaps $25\times$ to $0.16\%$.}
  \label{fig:fig1}
\end{figure*}

\section{Non-Clifford Echo-IQP Sampling Results}
\label{sec:iqp}

\subsection{Frame-channel reconciliation and angle sweep}

We first verify frame-tracked Echo-IQP across all three tested non-Clifford angles $\theta \in \{35^\circ, 55^\circ, 70^\circ\}$ on $\{q_4, q_6, q_8\}$ using within-shot paired comparisons between reset ($C$) and restless ($R$) execution (Wave~4C, 12 jobs, $196\,608$ shots). For the paired Wave~4C comparisons, $p_C^{\oplus}$ denotes the XOR-processed reset reference ($c_0 \oplus c_1$), whereas $p_C^{\mathrm{abs}}$ denotes the absolute reset-output distribution ($c_1$). Raw unmitigated restless (absolute reset $p_C^{\mathrm{abs}}$) distributions yield $\TVD$ against the ideal target of $0.1477$ ($0.1027$) at $\theta = 35^\circ$, $0.0967$ ($0.0754$) at $\theta = 55^\circ$, and $0.0791$ ($0.0598$) at $\theta = 70^\circ$.

At $\theta = 55^\circ$, the raw restless-versus-reset discrepancy is $\TVD(p_R, p_C^{\oplus}) = 0.03444$ ($3.44\%$), failing our pre-specified raw $1\%$ equivalence gate. In an input-conditioned diagnostic restricting $R$ to shots whose prior measurement outcome happens to be $x_{t-1} = 000$ ($25\,476$ samples---slightly above $196\,608/8 = 24\,576$ due to $T_1$ bias toward $\ket{000}$---versus $65\,536$ reset samples), the discrepancy drops to $\TVD(p_{R\mid 000}, p_C^{\oplus}) = 0.0056$ ($0.56\%$), below the finite-sample multinomial shot-noise expectation for these sample sizes ($\approx 0.74$--$0.78\%$, $97.5\%$ bound $1.21$--$1.25\%$). Using the independent eight-input mean $\bar{Q}$ (from wait-free row-shift jobs \texttt{w4c\_09}--\texttt{w4c\_12}; see Supplemental Material~\cite{SupplementalMaterial}), applying the independently calibrated pre-step channel $M_{\mathrm{pre}} = \bigotimes_{j=1}^3 M(f_j)$---with $f_j = (\epsilon_j - e_j)/(1 - 2e_j) = (4.56\%, 5.15\%, 3.92\%)$, where $\epsilon_j$ is the Block~A0 differential error rate and $e_j$ is the mean single-measurement readout error---reduces $\TVD(p_R, \bar{Q})$ from $0.03598$ ($3.60\%$) to $\TVD(p_R, M_{\mathrm{pre}}\bar{Q}) = 0.01122$ ($1.12\%$, larger than the sampling fluctuations estimated under a multinomial null simulation for $196\,608$ vs $262\,144$ draws with fixed calibration: $0.31\%$ mean, $0.50\%$ $97.5$th percentile; distinct from $\TVD(p_R, p_C^{\oplus}) = 0.03444$) [Fig.~\ref{fig:fig2}(b)]. The matched-input comparison and relaxation diagnostics are consistent with a substantial contribution from pre-step relaxation and label errors, without uniquely separating these effects from input-dependent gate errors or other history-dependent noise.

\subsection{Fresh post-recalibration $C$--$R_5$--$R_5$--$C$ replication and MSE scaling}

An initial production timing run in Wave~4C measured $4.20\times$ QPU speedup ($4.78\times$ wall-clock, $\VIF_{L_2} = 1.0084$), but one of its two reset reference jobs (\texttt{w4c\_15}) experienced a transient hardware glitch ($\TVD = 0.305$ vs $0.077$ on identical circuit SHA-256). To eliminate single-reference and stale-calibration concerns, we executed a clean, pre-specified, time-interleaved post-recalibration replication ($C_1$--$R_{5,2}$--$R_{5,3}$--$C_4$, Wave~4E jobs \texttt{w4e\_04}--\texttt{w4e\_07}, completed consecutively within $6.3\;\mathrm{min}$, zero glitched jobs) bracketed by fresh post-recalibration Block~A0 (\texttt{w4e\_03}) and end-of-epoch readout calibration (\texttt{w4e\_14}, $M_{\mathrm{ro,end}}$)~\cite{Bravyi2021RO,Nation2021RO}.

\begin{table*}[t]
\caption{Pre-specified post-recalibration Echo-IQP ($\theta = 55^\circ$) replication ($C$--$R_5$--$R_5$--$C$) on $\{q_4, q_6, q_8\}$ ($16\,384$ shots/job; $R_5$ yields $81\,920$ samples/job). For pooled rows, the reported QPU time is the mean execution time per job; total production QPU times are $16.470\;\mathrm{s}$ for $C$ and $18.154\;\mathrm{s}$ for $R_5$.}
\label{tab:iqp_rep}
\begin{ruledtabular}
\begin{tabular}{lcccc}
Job & Mode & QPU $t$ (s) & Raw $\TVD_{\mathrm{id}}$ & Mit. $\TVD_{\mathrm{id}}$ \\
\colrule
\texttt{w4e\_04} & $C_1$ & $8.280$ & $0.09946$ & \multicolumn{1}{c}{---} \\
\texttt{w4e\_07} & $C_4$ & $8.190$ & $0.09504$ & \multicolumn{1}{c}{---} \\
Pooled $C$ ($M_{\mathrm{ro,end}}^{-1}$) & $C$ & $8.235$ & $0.09659$ & $0.09057$ \\
\colrule
\texttt{w4e\_05} & $R_{5,2}$ & $9.169$ & $0.10316$ & \multicolumn{1}{c}{---} \\
\texttt{w4e\_06} & $R_{5,3}$ & $8.985$ & $0.10654$ & \multicolumn{1}{c}{---} \\
Pooled $R_5$ ($M_{\mathrm{A0}}^{-1}$) & $R_5$ & $9.077$ & $0.10485$ & $0.08289$ \\
Pooled $R_5$ (27-h stale $M_{\mathrm{A0}}^{-1}$) & $R_5$ & $9.077$ & $0.10485$ & $0.08307$ \\
\end{tabular}
\end{ruledtabular}
\end{table*}

Table~\ref{tab:iqp_rep} and Fig.~\ref{fig:fig2} summarize the replication. Collecting $5\times$ as many samples per shot increases QPU execution time by only $10.2\%$ ($8.235\;\mathrm{s} \to 9.077\;\mathrm{s}$), yielding a physical QPU throughput gain (relative to this platform's fixed initialization cycle) of
\begin{equation}
  G_{\mathrm{QPU}} = \frac{81\,920 / 9.077}{16\,384 / 8.235} = 4.54\times
\end{equation}
and a matching wall-clock gain of $G_{\mathrm{wall}} = 4.53\times$ ($93.87\;\mathrm{s}$ vs $103.55\;\mathrm{s}$). Across the five-step chains, the block-sum variance statistic from Eq.~\eqref{eq:vif} is $\VIF_{L_2} = 0.9985$, confirming negligible variance penalty from inter-step correlations in the histogram estimator; step-1 to step-5 variation ($\TVD(z_1, z_5) = 0.0104$--$0.0107$) is consistent with the finite-sample multinomial shot-noise expectation ($\approx 0.0114$ for $16\,384$ shots per step).

Because $M_{\mathrm{A0}}^{-1}$ has a larger inverse condition factor than single-measurement $M_{\mathrm{ro,end}}^{-1}$, mitigated restless sampling incurs roughly $1.44\times$ higher variance per individual sample, yet delivers a \emph{$3.15\times$ lower mitigated production variance coefficient per QPU-second} ($a_C = 5.00\times 10^{-4}\;\mathrm{s}$ vs $a_R = 1.59\times 10^{-4}\;\mathrm{s}$). To evaluate total estimation error cleanly without mixing conditional and unconditional conventions, we model stationary squared-$L_2$ risk as a function of production QPU budget $T$,
\begin{equation}
  \MSE_j(T) = \mathrm{Floor}_j + \frac{a_j}{T},
  \label{eq:mse}
\end{equation}
where $\mathrm{Floor}_j = B_j^2 + \Tr(\mathrm{Cov}_{\mathrm{cal},j})$ retains the shared finite-calibration variance floor in the asymptotic limit while subtracting only the production-shot covariance trace from the plug-in squared error. Using a $5\,000$-resample joint calibration-and-production bootstrap restricted strictly to post-recalibration data (\texttt{w4e\_14} for $C$, \texttt{w4e\_03} for $R_5$), we obtain $\mathrm{Floor}_C = 0.005263$ and $\mathrm{Floor}_R = 0.004469$, corresponding to an estimated difference $\Delta\mathrm{Floor}(R_5 - C) = -0.000793$ ($95\%$ shot-bootstrap CI $[-0.001448, -0.000137]$, whose endpoints correspond to $2.6\%$--$27.5\%$ of the estimated reset-sampling floor; $98.82\%$ of bootstrap replicates $< 0$) [Fig.~\ref{fig:fig2}(c)].

Two strict caveats govern this comparison. First, the contrast norm ratio relative to the uniform distribution $U$ is $\lVert p_{R,\mathrm{mit}} - U \rVert_2 / \lVert p_{C,\mathrm{mit}} - U \rVert_2 = 0.968$, confirming that $M_{\mathrm{A0}}^{-1}$ does not globally over-sharpen the distribution compared to $M_{\mathrm{ro,end}}^{-1}$; however, the shot-level bootstrap does not capture between-job drift or mitigation-model differences. Second, while the two reset jobs differ by $\TVD(C_1, C_4) = 0.0109$ (consistent with the $0.0114$ shot-noise null mean), the mitigated restless and reset distributions differ by $\TVD(p_{R,\mathrm{mit}}, p_{C,\mathrm{mit}}) = 0.0119$ ($0.0153$ using an $8\times 8$ SPAM matrix spanning pre- and post-recalibration), with respective $\TVD$ errors against the ideal target of $0.08289$ and $0.09057$. Within the specified stationary, calibration-inclusive risk model, restless sampling therefore has a $3.15\times$ lower production variance coefficient and no increase in the estimated asymptotic error floor, while equivalence within a $1\%$ $\TVD$ margin was not established. Finally, replacing the fresh Block~A0 calibration by the Wave~4A calibration acquired $27\;\mathrm{h}$ earlier changed the corrected distribution for the same production data by $2.2\times 10^{-4}\;\TVD$ [yellow markers in Fig.~\ref{fig:fig2}(a)], indicating low estimator sensitivity to calibration age on this workload.

\begin{figure*}[t]
  \centering
  \includegraphics[width=\textwidth]{figures/fig2_echo_iqp55_replication.pdf}
  \caption{Non-Clifford Echo-IQP ($\theta = 55^\circ$) reset-amortized replication on $\{q_4, q_6, q_8\}$. (a) Ideal distribution vs post-recalibration mitigated reset sampling ($C$, $M_{\mathrm{ro,end}}^{-1}$), mitigated five-step restless sampling ($R_5$, fresh $M_{\mathrm{A0}}^{-1}$), and $27\;\mathrm{h}$-stale Wave~4A $M_{\mathrm{A0}}^{-1}$ overlay ($\TVD = 0.00022$ on identical production data). (b) Frame-channel reconciliation: raw $R$ vs eight-input mean $\bar{Q}$ ($3.60\%$) drops to $1.12\%$ under independently calibrated pre-step channel $M_{\mathrm{pre}}\bar{Q}$ (larger than the $0.50\%$ $97.5$th-percentile null fluctuation); matched $\ket{000}$ inputs vs $p_C^{\oplus}$ give $0.56\%$ (below the $\approx 0.78\%$ null); mitigated Wave~4E $R_5$ and $C$ differ by $1.19\%$ $\TVD$ ($1\%$ equivalence gate not established). (c) Stationary squared-$L_2$ MSE vs production QPU time $T$: $4.54\times$ higher sampling rate ($\VIF_{L_2} = 0.9985$) yields $3.15\times$ lower mitigated production variance coefficient with no increase in estimated asymptotic floor.}
  \label{fig:fig2}
\end{figure*}

\section{Reset-Amortized Echo-DQC1 Trace Estimation}
\label{sec:dqc1}

\subsection{Alternating $\mathrm{Re}/\mathrm{Im}$ execution and gate-matched identity reference}

We next apply reset-amortized frame tracking to two-qubit diagonal unitary trace estimation ($\mathrm{DQC1}$) on $\{q_4, q_6, q_8\}$, using $q_6$ as the control ancilla and $(q_4, q_8)$ as the dirty target register. We target the separable diagonal phase unitary $U(\phi) = P(\phi)_{q_4} \otimes P(\phi)_{q_8}$, where $P(\phi) = \mathrm{diag}(1, e^{i\phi}) = e^{i\phi/2} R_z(\phi)$ and consequently $U(\phi) = e^{i\phi}[R_z(\phi)_{q_4} \otimes R_z(\phi)_{q_8}]$. Because a global phase on $U$ becomes a relative phase on the control qubit once controlled, the control phase must be retained in $\mathrm{c}\text{-}U(\phi)$; at $\phi = 60^\circ$, the exact eigenvalues $\{1, e^{i60^\circ}, e^{i60^\circ}, e^{i120^\circ}\}$ yield the non-trivial normalized complex trace
\begin{equation}
  \tau = \frac{\Tr[U(60^\circ)]}{4} = 0.3750 + 0.6495\,i = 0.7500\,e^{i\,60.00^\circ}.
\end{equation}
Each step compiles $\mathrm{c}\text{-}P(60^\circ)_{q_4}\cdot\mathrm{c}\text{-}P(60^\circ)_{q_8}$ using four native $\mathrm{CZ}$ gates ($\mathrm{CZ}(q_4,q_6)$ twice, $\mathrm{CZ}(q_6,q_8)$ twice), two flanking $R_z(\pm 30^\circ)$ rotations on control $q_6$ supplying the controlled-phase offset, and a central dynamical-decoupling $X$ echo on $q_6$ ($740\;\mathrm{ns}$ exact chronological schedule verified for both $\mathrm{Re}$ and $\mathrm{Im}$ quadratures across all computational inputs in Supplemental Material~\cite{SupplementalMaterial}), alternating $\mathrm{Re}$ and $\mathrm{Im}$ quadratures across the six measurements per shot: $(\mathrm{Re}, \mathrm{Im}, \mathrm{Re}, \mathrm{Im}, \mathrm{Re}, \mathrm{Im})$ (\texttt{w4e\_12}). To normalize circuit depolarization and coherent phase offsets without parameters fitted to $\tau$, we run an immediately adjacent \emph{gate- and duration-matched four-$\mathrm{CZ}$ identity reference} (\texttt{w4e\_13}, $\phi = 0^\circ$, $740\;\mathrm{ns}$) that preserves all four $\mathrm{CZ}$ gates, the $q_6$ echo, and barrier-separated $-X_{90};\texttt{wait(1)};X_{90}$ identity blocks so the compiler cannot simplify the sequence. The complex ratios formed below are reference-normalized estimators, not an exact inversion of a general noise channel (under state-dependent complex responses $g_r$, $\hat{\tau}_{60}/\hat{\tau}_0 = \sum_r g_r u_r / \sum_r g_r$).

Figure~\ref{fig:fig3}(c) confirms the core operational behavior: Step 1 (hardware reset $\ket{000}$) yields $\langle Z_6 \rangle = +0.673$ ($+0.690$ in identity reference), reflecting $\langle 00|U|00\rangle = 1$ rather than $\tau$. On the dirty steps $2$--$6$, the measured computational-basis probabilities of the register are close to uniform after terminal mixing (mean probabilities $[0.249, 0.250, 0.252, 0.249]$ on steps 3--6, $\lvert \langle Z_4 Z_8 \rangle \rvert \le 0.014$). Defining the raw complex frame-tracked ancilla averages $\hat{\tau}_{60}$ ($\phi = 60^\circ$) and $\hat{\tau}_0$ ($\phi = 0^\circ$ identity reference), we measure $\mathrm{Re}(\hat{\tau}_{60}) = +0.2099 \pm 0.0054$ (two-step block-sum variance inflation $\VIF_{\mathrm{Re},2} = 1.0036$) and $\mathrm{Im}(\hat{\tau}_{60}) = +0.3993 \pm 0.0041$ (three-step $\VIF_{\mathrm{Im},3} = 1.0016$), versus $\mathrm{Re}(\hat{\tau}_0) = +0.5873 \pm 0.0045$ and $\mathrm{Im}(\hat{\tau}_0) = +0.0870 \pm 0.0045$.

Critically, conditioning on the prior register outcome $\ket{r_4 r_8}$ exposes the diagnostic value of the four-$\mathrm{CZ}$ identity reference [Fig.~\ref{fig:fig3}(b)]. In the raw $\phi = 60^\circ$ data, $\ket{01}$ and $\ket{10}$---which ideally share $\phi = 60^\circ$---differ by $9.0^\circ$ ($59.4^\circ$ vs $68.4^\circ$). The $\phi = 0^\circ$ identity reference reveals a similar state-dependent contribution: $+5.3^\circ$ and $+5.0^\circ$ for $r_4 = 0$ versus $+12.2^\circ$ and $+11.2^\circ$ for $r_4 = 1$, identifying a $+6^\circ$--$7^\circ$ $q_4$-conditional phase offset (consistent with residual $q_4$--$q_6$ coupling or $\mathrm{CZ}(q_4,q_6)$ phase error). Forming the state-resolved ratio $\hat{\tau}_{60}(r)/\hat{\tau}_0(r)$ cancels this $q_4$ asymmetry to within $1.8^\circ$ ($54.36^\circ$ on $\ket{01}$ vs $56.12^\circ$ on $\ket{10}$) and obeys an additive phase model $\phi(r_4, r_8) = \phi_{00} + \delta_4 r_4 + \delta_8 r_8$ with $\phi_{00} = +4.42^\circ\;[+2.01^\circ, +6.80^\circ]$, $\delta_4 = +51.70^\circ\;[+48.18^\circ, +55.40^\circ]$, $\delta_8 = +49.94^\circ\;[+46.48^\circ, +53.46^\circ]$, and a non-additive interaction statistically compatible with zero ($\phi_{11} - \phi_{10} - \phi_{01} + \phi_{00} = +0.04^\circ\;[-5.23^\circ, +5.16^\circ]$).

\subsection{Probing register-polarization sensitivity with post-wait $X_{\mathrm{reg}}$}

Despite matching the ideal modulus closely ($\lvert \hat{\tau}_{60}/\hat{\tau}_0 \rvert = 0.7597\;[0.7413, 0.7786]$ vs $0.7500$), the plain global ratio $\hat{\tau}_{60}/\hat{\tau}_0 = 0.4483 + 0.6133\,i$ exhibits a $-6.16^\circ$ phase lag ($\arg = 53.84^\circ\;[52.27^\circ, 55.41^\circ]$) and an $11\%$ total complex error $\lvert \hat{\tau}_{60}/\hat{\tau}_0 - \tau \rvert = 0.0817\;[0.0619, 0.1032]$ ($\mathrm{Re}$ and $\mathrm{Im}$ deviate by $6.7\sigma$ and $3.9\sigma$, using bootstrap standard errors). Two mechanisms plausibly contribute: (i) forward $T_1$ relaxation of the dirty register during the $600\;\mathrm{ns}$ wait shifts register weight from $\ket{11}$ ($120^\circ$) toward $\ket{00}$ ($0^\circ$), pulling $\arg(\tau)$ downward (for excitation probability $q$, the ideal-gate model predicts $[(1-q)+qe^{i60^\circ}]^2$, giving $0.4488 + 0.6041\,i$ at $53.39^\circ$ for $q = 0.45$); and (ii) gate-dependent conditional phase errors, evidenced directly by the state-resolved increments $\delta_4, \delta_8 \approx 50^\circ$--$52^\circ$ plus common offset $\phi_{00}$ (note that label mixing also attenuates label-conditioned slopes).

To probe register-polarization sensitivity experimentally, we executed a matched pair of jobs (\texttt{w4f\_01}, \texttt{w4f\_02}) inserting a single parallel flip $X_{q_4} X_{q_8}$ immediately after the $600\;\mathrm{ns}$ wait on dirty steps $2$--$6$ ($+20\;\mathrm{ns}$ duration; exact permutation of $\{00,01,10,11\}$ leaving $\Tr(U)$ invariant). Table~\ref{tab:dqc1} and Fig.~\ref{fig:fig3}(a) show the result. Adding the post-wait register-$X$ layer changed the reference-normalized trace phase by $+6.31^\circ\;[+4.09^\circ, +8.44^\circ]$ between the acquired plain and register-flipped runs, moving the pre-specified all-dirty-step ratio from $53.84^\circ$ to $60.14^\circ\;[+58.62^\circ, +61.68^\circ]$ and cutting the total complex error by $43\%$ to $\lvert \hat{\tau}_{60}/\hat{\tau}_0 - \tau \rvert = 0.0467\;[0.0294, 0.0673]$.

Crucially, however, we do not interpret $60.14^\circ$ as exact cancellation of $T_1$ error alone. Because $X_{q_4} X_{q_8}$ acts \emph{after} the $600\;\mathrm{ns}$ wait, it reverses the register polarization to $q \approx 0.52$--$0.55$ at gate entry; on ideal $60^\circ$ gates, $[(1-q)+qe^{i60^\circ}]^2$ predicts $62.6^\circ$--$66.6^\circ$ across $q = 0.52$--$0.55$ (specifically $0.2988 + 0.6907\,i$ at $66.61^\circ$ for $q = 0.55$) rather than $60.0^\circ$. Moreover, in the pre-specified steps $2$--$6$ of \texttt{w4f\_01/02}, the modulus ($0.7966$, $4.7\sigma$) and imaginary component ($+0.6909$, $4.3\sigma$) exceed nominal values. Thus, the plain and register-flipped experiments constrain models of polarization bias and conditional phase errors, but the present analysis does not uniquely identify their separate contributions.

As an exploratory symmetrized estimator, we average the independently reference-normalized plain and register-flipped ratios across all four full shot distributions, obtaining $0.4224 + 0.6521\,i = 0.777\,e^{i\,57.1^\circ}$ (full four-job shot-bootstrap CIs in Table~\ref{tab:dqc1}; $\mathrm{Re}$ lies $6.2\sigma$ above nominal $0.3750$, total complex deviation $6.3\%$ from nominal $0.75\,e^{i\,60^\circ}$). Under a common response model with equal and opposite register-polarization perturbations, this average cancels terms odd in that perturbation; because the runs were acquired separately and exhibit different transient responses, we do not interpret this average as an experimentally isolated removal of all $T_1$-induced bias. As an additional post-hoc diagnostic, we observe that Step 2 immediately following reset Step 1 carries a $+1.91\;\mathrm{pp}$ $\ket{00}$ excess ($P_{00} - P_{11} = 3.46\;\mathrm{pp}$) that $X_{\mathrm{reg}}$ inverts into a Step-2 transient excess on $\ket{11}$; restricting \texttt{w4f\_01/02} to steady-state steps $3$--$6$ yields $0.3809 + 0.6615\,i = 0.7633\,e^{i\,60.06^\circ}$ ($\lvert \hat{\tau} - \tau \rvert = 0.0133$ point estimate; the upper endpoint of the reported $95\%$ bootstrap interval is $0.0381$, or $5.08\%$ relative error). We retain this steady-state subset strictly as a diagnostic rather than a replacement for the pre-specified headline.

\begin{table*}[t]
\caption{Reset-amortized Echo-DQC1 ($\phi = 60^\circ$) normalized by its gate- and duration-matched four-$\mathrm{CZ}$ identity reference ($\phi = 0^\circ$) on $\{q_4, q_6, q_8\}$. Brackets denote $95\%$ shot-bootstrap CIs ($5\,000$ resamples preserving within-shot correlations).}
\label{tab:dqc1}
\begin{ruledtabular}
\begin{tabular}{lcccc}
Estimator & $\mathrm{Re}(\hat{\tau}_{60}/\hat{\tau}_0)$ & $\mathrm{Im}(\hat{\tau}_{60}/\hat{\tau}_0)$ & $\arg$ (deg) & $\lvert \hat{\tau} - \tau \rvert$ \\
\colrule
Ideal $\tau$ & $+0.3750$ & $+0.6495$ & $+60.00$ & $0$ \\
Plain (s2--6) & $+0.4483$ $[+0.427, +0.470]$ & $+0.6133$ $[+0.595, +0.631]$ & $+53.84$ $[+52.3, +55.4]$ & $0.0817$ $[0.062, 0.103]$ \\
$+X_{\mathrm{reg}}$ (s2--6) & $+0.3966$ $[+0.375, +0.418]$ & $+0.6909$ $[+0.672, +0.710]$ & $+60.14$ $[+58.6, +61.7]$ & $0.0467$ $[0.029, 0.067]$ \\
Plain$+X_{\mathrm{reg}}$ avg\footnote{Exploratory 50/50 average across the four separately acquired jobs (joint 4-job shot bootstrap).} & $+0.4224$ $[+0.407, +0.438]$ & $+0.6521$ $[+0.640, +0.665]$ & $+57.07$ $[+56.0, +58.1]$ & $0.0475$ $[0.033, 0.063]$ \\
\colrule
$+X_{\mathrm{reg}}$ ss3--6\footnote{Post-hoc steady-state diagnostic excluding Step 2 after reset.} & $+0.3809$ $[+0.358, +0.404]$ & $+0.6615$ $[+0.640, +0.683]$ & $+60.06$ $[+58.4, +61.9]$ & $0.0133$ $[0.004, 0.038]$ \\
\end{tabular}
\end{ruledtabular}
\end{table*}

\begin{figure*}[t]
  \centering
  \includegraphics[width=\textwidth]{figures/fig3_echo_dqc1_trace.pdf}
  \caption{Reset-amortized Echo-DQC1 ($\phi = 60^\circ$) trace estimation on $\{q_4, q_6, q_8\}$. (a) Complex plane of gate-matched normalized trace $\hat{\tau}_{60}/\hat{\tau}_0$: plain execution (red square, $53.84^\circ$), pre-specified post-wait $+X_{\mathrm{reg}}$ execution (blue triangle, $60.14^\circ$, $+6.31^\circ$ shift), exploratory symmetrized plain$+X_{\mathrm{reg}}$ average (purple cross, $0.777$ at $57.1^\circ$, $6.3\%$ from nominal), post-hoc steady-state diagnostic steps $3$--$6$ (green diamond, $1.8\%$ point error), and exact nominal $\tau = 0.75\,e^{i60^\circ}$ (orange star). (b) State-resolved conditional phases showing that the four-$\mathrm{CZ}$ identity reference (orange bars) captures and cancels the $+6^\circ$--$7^\circ$ $q_4$-conditional phase offset. (c) Step-by-step frame-tracked ancilla signal contrasting reset Step 1 ($\langle 00|U|00\rangle$) against alternating $\mathrm{Re}/\mathrm{Im}$ dirty trace steps $2$--$6$; inset shows the resulting four-bin dirty register probabilities centered near $1/4$.}
  \label{fig:fig3}
\end{figure*}

\section{Discussion and Outlook}
\label{sec:discussion}

Our experiments demonstrate on a three-qubit chain that reset-amortized execution with classical frame tracking extends naturally to non-Clifford IQP sampling and diagonal $\mathrm{DQC1}$ unitary trace estimation on a cloud-accessible gate-level processor. Three practical insights and explicit scaling limits emerge:

First, \emph{the available classical measurement record limited the demonstrated chains to $K = 5$ ($4.54\times$ QPU speedup relative to \texttt{Tuna-9}'s fixed $\approx 503\;\mu\mathrm{s}$ shot cycle).} Larger measurement records would permit longer chains, but their useful length remains unmeasured and will depend on transmon $\ket{2}$ leakage, measurement-induced transitions, relaxation, and temporal correlations; chains with $K \sim 20$--$50$ are a proposed future benchmark rather than an established operating range. Similarly, factorized $M_{\mathrm{A0}}$ mitigation assumes weak inter-qubit transition correlations (tested on three qubits here, where it incurs roughly $1.44\times$ higher variance per sample than single-measurement readout mitigation) and avoids explicitly storing ($O(4^n)$) and densely factorizing ($O(8^n)$) a full $2^n \times 2^n$ assignment matrix; scaling to larger registers depends on calibration resources, estimator variance growth across qubits, and solver structure, where matrix-free and subspace methods provide practical alternatives~\cite{Nation2021RO} alongside targeting marginals or low-weight observables.

Second, \emph{screening repeat-measurement channels (Block~A0) is essential on this device before applying factorized mitigation.} Standard single-qubit readout fidelity metrics miss correlated $q_4\to q_2$ excitation-transfer signatures ($4.08\%$) that degrade factorized XOR mitigation. Once a low-crosstalk triple is selected, a single Block~A0 job validates approximate factorizability and defines an independently calibrated correction matrix $M_{\mathrm{A0}}$; replacing the fresh calibration by a calibration acquired $27\;\mathrm{h}$ earlier changed the corrected distribution for the same production data by only $2.2\times 10^{-4}\;\TVD$.

Third, \emph{gate-matched identity references and post-wait $X_{\mathrm{reg}}$ pairs provide practical diagnostics of register-polarization sensitivity and conditional phase errors in reset-amortized diagonal $\mathrm{DQC1}$}, without adding extra qubits or active reset hardware, though our demonstration is limited to a separable two-qubit diagonal unitary with closed-form trace.

Finally, mitigated restless and reset distributions differ by $1.19$--$1.53\%$ $\TVD$; equivalence within a $1\%$ $\TVD$ margin was not established. Future work will scale classical frame tracking to larger commuting IQP sublattices, measure $\ket{2}$ leakage directly over deeper chains, and integrate echo-compiled restless blocks with dwell-aware compilation.

\begin{acknowledgments}
The author thanks QuTech (TU Delft and TNO) for public cloud access to the physical \texttt{Tuna-9} superconducting quantum processor via the Quantum Inspire platform. This is AI-assisted research directed, audited, and supervised by Robert Kadlec (Masaryk University, Brno, Czech Republic; executed with Antigravity/Gemini and subjected to independent pre-submission adversarial audits using OpenAI ChatGPT 6 Pro and Anthropic Claude Fable 5.2). The author assumes full scholarly responsibility for the integrity, accuracy, and publication of all reported results.
\end{acknowledgments}

\section*{Data Availability}
All $100\%$ lossless SHA-256-verified raw histogram archives supporting the analyses in this article ($7$ archives, $65$ jobs, $1\,064\,960$ physical shots), exact statevector verification scripts, pre-registration manifests, adversarial audit records, and one-command reproduction code (\texttt{reproduce\_all\_numbers.py}) are deposited openly in Zenodo (v1.0.0, DOI:\,\href{https://doi.org/10.5281/zenodo.25259742}{10.5281/zenodo.25259742}; the earlier exploratory multi-track preprint is archived separately at DOI:\,\href{https://doi.org/10.5281/zenodo.25218366}{10.5281/zenodo.25218366}).

\bibliography{references}

\end{document}